\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,hyperref,fancyhdr}
\newtheorem{thm}{Theorem}\newtheorem{prop}{Proposition}\newtheorem{lem}{Lemma}
\newcommand{\osc}{\operatorname{osc}}\newcommand{\dist}{\operatorname{dist}}
\title{An Ivrii-Type Theorem for Planar Billiards with Oscillating Tangent Angles}
\author{Requirebuzz}\date{1 January 2027}
\begin{document}
\maketitle
\begin{abstract}
For bounded planar billiards with compact embedded $C^1$ boundary, assume that locally the tangent angle has two-sided oscillation of order $h^\alpha$, $0<\alpha<1$, on every short arc of length $h$. The periodic states have collision measure zero. For every fixed period the measure of regular approximate returns decays by a positive power of their tolerance, and the closure of the regular periodic set has upper box dimension strictly below two. These conclusions include billiards with nonconvex boundary and control trajectories approaching grazing. We give examples at each exponent, a nullity result for mixed rough and dispersing arcs, and a separate reduction for Lipschitz billiards at periods at most five.
\end{abstract}
\section{The statement and the two paths}
For a local tangent angle $\tau$ in arc length, our condition is
\begin{equation}\label{osc}
 c |I|^\alpha\le\osc_I\tau\le C|I|^\alpha
\end{equation}
on every sufficiently short interval in the chart. This is stronger than $C^{1,\alpha}$ regularity, and explicitly excludes a locally Lipschitz tangent. Write $T$ for the ordinary first-collision map on regular states, and $\mu$ for collision measure. In absolute direction coordinates, $d\mu=|n\cdot v|\,d\ell\,d\theta$.
\begin{thm}\label{main}
Suppose every boundary point is on a chart satisfying \eqref{osc}. Then the set of regular periodic states has collision measure zero. For each fixed $q\ge 3$ there exist $d_q>0$ and $C_q$ such that
\[
 \mu\{p:T^q p\text{ regular},\ \dist(T^qp,p)\le\varepsilon\}
 \le C_q\varepsilon^{d_q}.
\]
The closure of the regular $q$-periodic states has upper box dimension strictly below two. These conclusions hold in absolute incoming or outgoing coordinates and in angle-relative-to-boundary coordinates, with possibly different positive exponents.
\end{thm}

More locally, label a regular cyclic itinerary $P_0,P_1,\ldots,P_{q-1}$. Fix the location $y$ at $P_1$ and vary the incoming angle $\nu$ in an interval of length $h$. Follow backward through the first $k$ reflection points $P_0,P_{q-1},\ldots,P_{q-k+1}$, with $1\le k\le q-2$, to the position $R$ at $P_{q-k}$. Follow the complementary forward path from $P_1$, arriving at $S$ on the same local arc. A periodic point must satisfy $F=R-S=0$. Assume \eqref{osc} with respective exponents on the $k$ backward reflection arcs, and denote their product by $A$. On the forward intermediate reflection arcs $P_2,\ldots,P_{q-k-1}$ require only upper H\"older estimates, with product $B$ (empty product one). If $A<B$, the local periodic set is null. If the base tangent is H\"older with exponent $\rho>0$, its local upper box dimension is below two. For example, at period five two consecutive rough reflections suffice when the intervening forward exponent exceeds their product; three consecutive rough reflections suffice without a comparison. The arguments apply even at normal incidence, but not at grazing.

For the local proof, the intersection position of a ray with a transverse $C^1$ curve is $C^1$ in its starting position and angle. Its absolute angular derivative is the flight length divided by the absolute normal component at the endpoint, hence is uniformly bounded above and below near a fixed regular itinerary. The first backward intersection ranges over an interval of length comparable to $h$ and the first forward intersection has oscillation $O(h)$. At a reflection from previous and present arc coordinates $s_-,s$, write the next coordinate as $H(s,2\tau(s)-\theta(s_-,s))$, where $\theta$ is the incoming chord angle. If the oscillation of $s$ is $D$ and that of $s_-$ is $O(D)$, the oscillation of the output is between $c'D^\alpha-C'D$ and $C''(D^\alpha+D)$. For the lower bound, use preimages of the two tangent-angle extrema on the interval $s(J)$, vary the input angle first with initial point fixed, then move the point, and use the lower angular derivative. The direction function $\theta$ is locally Lipschitz because the chord length is positive. Thus the next step has oscillation comparable with $D^\alpha$, and the previous coordinate meets the same input condition at that step. With only an upper estimate one instead bounds the maximum of the two previous oscillations. Consequently
\[
 c_1h^A\le\osc_J R\le C_1h^A,\quad \osc_J S\le C_2 h^B,
 \qquad c_*h^A\le\osc_J F\le C_*h^A .
\]
The last pair holds on every sufficiently small interval. It uses solely the local branches, including states outside the periodic set.

There is a point where $|F|\ge c_*h^A/2$ and, on one side inside the interval, a subinterval of length $\eta h$ with $|F|\ge c_*h^A/4$, for $\eta=\min(1/2,(c_*/(4C_*))^{1/A})$. Divide into $M>2/\eta$ equal parts and iterate, omitting a part. Put $\sigma=1-\log(M-1)/\log M$. The zero slice can be covered by $O(r^{-1+\sigma})$ intervals of size $r$, and stopping at scale $\asymp\delta^{1/A}$ gives sublevel length $O(\delta^{\sigma/A})$. Fubini gives nullity. For incoming coordinates the variation of $F$ with the base location is bounded with exponent $\gamma=\min(A,\rho B)$; for outgoing or relative-angle coordinates $\gamma=\rho A$ works. A base interval of width $b$ then uses $O(r^{-1+\sigma})$ angular intervals of width $r=b^{\gamma/A}\ge b$, by taking the sublevel set at its representative. Dividing the rectangles into side-$b$ squares gives $O(b^{-2+\sigma\gamma/A})$. For approximate return in incoming coordinates, $S(p)=R(T^q p)$ along the selected branches, and $R$ is jointly $A$-H\"older. Thus near-return tolerance $\varepsilon$ gives sublevel tolerance $C\varepsilon^A$. Outgoing or relative-angle coordinates allow the same bound with a smaller exponent through the base tangent's H\"older estimate. These estimates initially apply on regular charts only.

\paragraph{A uniform Hausdorff gap on the regular branches.}
When the two-sided oscillation hypothesis holds on the entire boundary, a fixed period $q\ge3$ also admits a direct branchwise proof of a uniform positive Hausdorff gap, without the global grazing estimates. Choose the finite cover with common oscillation constants $c,C$ and minimum exponent $a>0$. Use $k=q-2$. Shrink each individual regular chart until the absolute angular derivative of its $i$th flight lies between $m_i/2$ and $2m_i$, where $m_i>0$ is its value at the chart center. At the $i$th reflection the dominant angular contribution bounds the resulting position oscillation between $(m_i c/2)D^{\alpha_i}$ and $8m_i C D^{\alpha_i}$, after shrinking the input scale enough to absorb the $O(D)$ error. Thus its upper to lower ratio is at most $(16C/c)$ times the previous ratio to the power $\alpha_i$. The factor $m_i$ cancels. Absorbing the one-flight forward oscillation changes the ratio by only an absolute factor. Consequently the omission fraction in the equal-interval subdivision can be bounded below using $q,c,C$ and $A\ge a^{q-2}$; take a common $\sigma>0$. The preceding covering bound gives the Hausdorff dimension gap at least $a\sigma$ in all three coordinates, since $\gamma/A\ge a$ here. Countable regular charts suffice by countable stability of Hausdorff dimension. Neither their individual minimum scales nor their error constants need be uniform; it is the dimension gap that is uniform, not a tube estimate or a gap common to all periods.

\section{Uniform estimates outside a grazing set}
Choose finitely many boundary charts with common bounds $c,C$ and exponents in $[a,\bar a]\subset(0,1)$. In the space of directed lines, use angle $\theta$ and intercept $b=P\cdot N(\theta)$ with $N$ the unit normal to the line. Let $\mathcal L$ be the set of tangent lines, including both orientations. On an arc of length $l$, the direction varies by $O(l^a)$ and, after the area-preserving shear $b\mapsto b-P_*\cdot N(\theta)$, the intercept varies within $O(l^{1+a})$. This follows by integrating the tangent along the arc. Taking $l=t^{1/(1+a)}$ gives
\[
 |(\mathcal L)_t|\ll t^{2a/(1+a)}.
\]
There are $O(1/l)$ arcs, each contributing area $O(tl^a)$. The Jacobian of outgoing phase space to lines is $|n\cdot v|$. The collision measure where it is below $u$ is $O(u^2)$. On the rest, each line has at most $O(u^{-1/a})$ preimages: between successive intersections on one component the intercept derivative is zero somewhere, and the H\"older tangent implies separation in arc length. Hence
\begin{equation}\label{bad}
 \mu\{p:L(p)\in(\mathcal L)_t\}\ll
 u^2+u^{-1/a}t^{2a/(1+a)}\ll t^\xi,\qquad
 u=t^{a^2/(1+a)},\quad \xi>0 .
\end{equation}
Free flight preserves the measure by the area formula and pairing the endpoints of each line interval inside the domain; reflection preserves the angular measure at fixed position, with equal absolute normal components. Thus the measure of states with any of the first $q$ lines bad is also $O_q(t^\xi)$.

If a line is distance at least $t$ from all tangent lines, then throughout a line ball of radius $t/4$ all intersections have normal component bounded below by a constant times $t$. Otherwise the tangent at an intersection is $O(|n\cdot v|)$ away in both coordinates. The intersections continue on this ball and their order cannot change: along a line segment of parameters, the implicit function theorem and compactness continue each simple root, and a collision of two roots would be tangency. Distinct intersections are separated by $\gtrsim t^{1/a}$ along the chord, by the same Rolle and H\"older estimate and the uniform local relation of Euclidean and arc-length distance. Thus (for sufficiently small radii $r$ given by a fixed positive power of $t$) $j$ successive good lines give
\[
 \dist(T^jp,T^jp')\le C t^{-K}r^{a^j}.
\]
The same estimate in reverse has at most one initial additional H\"older loss if input is outgoing. The estimates follow stepwise from the intersection derivative bound $O(t^{-1})$ and from the H\"older reflection rule. Locally all angular derivatives of intersections are within factors $1/2,2$ of their central values $m_i$, with $ct^{1/a}\le m_i\le Ct^{-1}$; choose a smaller fixed power radius by continuity with the above quantitative H\"older bounds. The angular derivatives of chords and the dependence on the starting point are bounded by powers of $t^{-1}$.

For a good near-return center choose the two paths with $k=q-2$ (one forward flight). Define the backward branch from the actual returned state $T^q p_0$ first, so it is valid there even when the center is not periodic, and extend it to the initial state using smallness of the tolerance and the preceding estimates. It computes $R(T^q p)=S(p)$ wherever the desired return uses that itinerary. At fixed base point conversion from outgoing to incoming angle is an isometry. In the backward induction, each output's dominant oscillation is comparable to $m_iD^{\alpha_i}$. The error $O(t^{-K}(D+D_-))$ is absorbed for $h\le t^N$ with $N$ sufficiently large: by induction, $D_-/D\le Ct^{-K}$, and $D^{1-\alpha_i}\le Ct^{-K}h^{a^q(1-\bar a)}$. The ratio of upper and lower constants is multiplied by at most $16C/c$ after raising the previous ratio to $\alpha_i$; the factor $m_i$ cancels. The one-flight forward oscillation is also absorbed. Thus $C_*/c_*$ in the hole argument is uniform, while $c_*\gtrsim t^K$. Since $A\ge a^{q-2}$, a uniform $\sigma>0$ is available. On near-returns, $|F|\le Ct^{-K}\varepsilon^{\rho A}$ from the same reverse itinerary, using local exponents in order, where $\rho\ge a$ accounts for the first outgoing-to-incoming conversion. The slice bound is $Ct^{-K}\varepsilon^{a\sigma}$. Use a grid of mesh $t^N$, one good near-return center per intersecting cell, to sum at a polynomial cost in $t^{-1}$. Combining with \eqref{bad} gives $C(t^\xi+t^{-K}\varepsilon^{a\sigma})$ for $\varepsilon\le t^N$. Take $t=\varepsilon^\lambda$ for sufficiently small positive $\lambda$.

For the $r$-neighborhood of the periodic set, if a witnessing periodic point has a first bad line, its $j$ preceding good lines imply that every admissible point within $r$ has the corresponding line in $(\mathcal L)_{2t}$. If all are good, the nearby point is a regular approximate return of tolerance $Ct^{-K}r^{a^q}$. Using both bounds and choosing $t=r^\lambda$ gives neighborhood collision measure $O(r^\zeta)$ for some $\zeta>0$. The portion with normal component at most $u$ has coordinate area $O(u)$, while the remaining area is $O(r^\zeta/u)$. Outside the outgoing side the neighborhood lies in an angle band of width $O(r^a)$ by H\"older regularity of its boundary. Thus the ambient area is $O(r^{\min(a,\zeta/2)})$. Taking the closure does not change open tubes. Incoming and relative-angle changes and their inverses are H\"older of exponent $a$, and each preserves coordinate area by Fubini because it acts isometrically on every fixed-position angular fibre. The inverse image of a tube of radius $r$ in the new coordinates lies inside a tube of radius $Cr^a$ in the old ones. The same power estimate with a reduced positive exponent proves the dimension assertion in the new coordinates. This proves Theorem~\ref{main}.

\section{Examples, mixed boundaries and short periods}
Fix $0<\alpha<1$ and choose an even integer $b$ with $b^{1-\alpha}-1>\pi$. The function
\[
 W(t)=\sum_{j\ge0} b^{-j\alpha}\cos(2\pi b^jt)
\]
has two-sided oscillation of order $h^\alpha$ on every interval of length $h$. Choose $n$ with $b^{-n}\le h<b^{1-n}$. Summing the Lipschitz bounds below $n$ and the tail above $n$ gives the upper bound. In the interval take a maximum and minimum of the $n$th term separated by half its period. All higher-frequency values at these two points agree because $b$ is even. The lower terms differ by at most $\pi b^{-n\alpha}/(b^{1-\alpha}-1)$, leaving a difference at least $b^{-n\alpha}$. The mean is zero. For small $\lambda>0$, the radial graph
\[
 r(t)=1+\lambda\int_0^t W(s)\,ds,\qquad
 P(t)=r(t)(\cos 2\pi t,\sin 2\pi t)
\]
is a simple closed $C^{1,\alpha}$ curve. Its tangent angle is locally $2\pi t+\arg(r'+2\pi i r)$, whose derivative with respect to $r'$ has absolute value uniformly bounded below. Changes due to $t,r$ are $O(h)$ and arc length is bi-Lipschitz in $t$. The two-sided oscillation follows. In a smooth regular boundary chart one can add a smoothly cut off primitive to a short graph segment, giving examples with both rough and smooth arcs.

On a rough arc there is no positive-length subset on which the tangent angle agrees with a $C^1$ representative. Near a density point on such a set, the agreement set is an $o(h)$-net on length-$h$ intervals. Approximating both extrema by net points and using the H\"older bound would give $O(h)+o(h^\alpha)$ oscillation. More generally the local hole argument works with increasing continuous oscillation moduli $\omega_i$, comparable under fixed rescaling, with $h=o(\omega_i(h))$ on the lower-bound side. If the reverse composition $\Omega$ dominates the forward composition by a little-oh comparison and $\lim_{\eta\downarrow0}\limsup_{h\downarrow0}\Omega(\eta h)/\Omega(h)=0$, the same splitting yields a power reduction in the covering number of each direction slice. Examples include $h^\alpha(\log(1/h))^\beta$ for any real $\beta$ and $0<\alpha<1$.

\begin{prop}
If each regular collision is on a rough arc satisfying \eqref{osc} or on a $C^2$ dispersing arc (allowing a flat arc), all regular periodic states are null. Seams of zero length may be discarded. There is no global power-law assertion for this mixed case.
\end{prop}
\begin{proof}
Measure curvature positively toward the interior, so dispersing means $\kappa\le0$. With transverse frame transported by reflection, variations $(X,Y)$ in transverse displacement and angle evolve in flight by $(X+lY,Y)$ and in reflection by $(X,Y-2\kappa X/s)$, where $s$ is the absolute normal component. The latter follows by varying the impact arc by $X/s$ with the transported convention and doubling the tangent-angle variation. From $(0,1)$ after any positive flight one retains $X>0$, $Y\ge1$ along a dispersing chain. The position at the final transverse arc has nonzero angular derivative. A fully dispersing itinerary is therefore null by the fixed-location direction slices. Otherwise choose $P_0$ rough and $P_1$ its successor. In the backward path from the fixed $P_1$ to $P_2$, combine each dispersing chain between rough reflections into a $C^1$ transfer with absolute position derivative bounded away from zero in the initial angle and derivative bounded in the other coordinates. At each rough stage, position oscillation $D$ and incoming-angle oscillation $O(D)$ are mapped to position oscillation comparable to $D^\alpha$ and new angle oscillation $O(D^\alpha)$. Induction gives the reverse exponent $A<1$; the forward flight has exponent one. Apply the slice proof.
\end{proof}

Period one is impossible for a regular positive-length flight. In the all-rough setting a one-step near return requires a short chord, so the normal component is $O(\varepsilon^a)$ and its collision measure is $O(\varepsilon^{2a})$. A regular two-periodic state is normal to the boundary, so is null and its graph has upper box dimension at most $2-a$. For two-step near returns, outside the exceptions in \eqref{bad}, the first flight is at least $ct^{1/a}$. If the second returns within $\varepsilon$ in position, its direction is within $O(\varepsilon t^{-1/a})$ of the reverse first chord. The intermediate normal incidence is required up to that error. By invariance the bound is $O(t^\xi+\varepsilon t^{-1/a})$, which yields a power.

\section{Separate reduction for Lipschitz boundaries}
Call a set of points in a boundary graph $f$ comparable if $f$ and $f'$ agree there with two $C^1$ functions $F$ and $g$, respectively. At its density points $F'=g$, but agreement on neighboring points is not required. Let $G$ be a maximal-measure union of countably many comparable pieces, obtained by taking a sequence of such unions approaching the supremum. A collision outside $G$ is called exceptional. Positions alone always admit countably many $C^1$ representatives up to a null set: restrict differentiability and the first-order remainders to compact pieces of continuity and uniform differentiability, then use Whitney extension. We restrict to regular transverse collisions and choose charts countably. The collision measure formula still follows by the area formula on the rectifiable boundary and pairing line intervals. Singular or tangential endpoints have null projection for almost all directions. Neighboring impact arc coordinates $a,u$ therefore have a positive density on the regular branch, namely $|n_A\cdot v|\,|n_P\cdot v|/|P-A|$. Measures are preserved by reversal and by cyclic relabeling of the collisions. A position representative need not give first collision outside the subset being studied.

\begin{lem}[One-reflection nonfocusing]
Fixing the preceding impact position, the derivative of the following impact location with respect to the incident direction is nonzero almost everywhere on a regular itinerary whose middle impact is comparable.
\end{lem}
\begin{proof}
This is the nonfocusing statement also appearing in \href{https://hexagonmath.org/pdf/2612.13020v1}{Peng--Wu, Proposition 21.8}. Let $A,P,B$ be the three positions, $a,u$ the first two arc coordinates, and $k=\lambda'(u)$ for the middle tangent-angle representative. In the middle tangent-normal frame write the incoming and outgoing directions as $(c,-s),(c,s)$, $s>0$. Put $p=|P-A|^{-1}$, $r=|B-P|^{-1}$, $D=r-p$. The focusing condition is $B_u=0$. On it the chord angle derivatives are $sp,sr$; therefore, with $a$ fixed,
\[
 k=L=s(p+r)/2,\quad p_u=-cp^2,\quad r_u=cr^2,\quad
 c_u=-s^2D/2,\quad s_u=csD/2.
\]
Differentiating $L$ and then the $C^1$ function $H=\tfrac32 LcD$ at focusing points gives
\[
 L_u=H,\qquad H_u=\tfrac32 L\left((2c^2-s^2/2)D^2+2L^2c^2/s^2\right).
\]
This computation does not differentiate $k$. If the focusing set has positive measure, the integrals of squared slice lengths furnish a reference $a_0$ whose slice intersects the other $a$ slices in a set of positive planar measure. At density points of the intersections the two $C^1$ functions $L(a,u)$ and $L(a_0,u)$ agree and have equal derivatives, so $H$ agrees there as well; using density points again gives equality of $H_u$. Fubini gives one $u$ at which all three values agree for a positive-measure set of $a$. Normal incidence $c=0$ can be discarded since $A$ varies transversely at fixed $P$. Thus $L>0$ and $cD$ are fixed, while the bracket equals $\big(\tfrac52-\tfrac1{2t}\big)(cD)^2+2L^2t/(1-t)$ for $t=c^2\in(0,1)$. It is strictly increasing, permitting at most two incoming directions. This contradicts transversality of the arc $A$ at a fixed $P$.
\end{proof}

\begin{prop}
For a regular $q$-return with $3\le q\le5$, the set with exactly one, two, or three exceptional collisions is null. For exactly three exceptions the statement holds whenever two among the three cyclic gaps have at most one intermediate point, and hence up to $q=6$. This is a reduction, not an exclusion of the zero-exception case.
\end{prop}
\begin{proof}
If three exceptions occur, choose them cyclically as $X,Y,Z$ with both gaps incident to $Y$ having at most one intermediate point. Such a choice exists in the range stated. The first gap yields product coordinates $(x,y)$, by the neighboring-position formula if adjacent, otherwise by the nonfocusing lemma and the inverse function theorem. Fix $x$ on a positive-measure $y$-slice. The direction of the short path toward $Y$ is a $C^1$ function of its endpoints (reverse the nonfocusing calculation if needed). At the fixed $X$ reverse reflection uses a constant tangent. Trace backward on the complementary path to determine $Z$ as a $C^1$ function of $y$. Every intermediate point on that path is comparable, while at $Z$ only the position is needed. The short $Y,Z$ gap recovers the other direction at $Y$ by its chord or by the local inverse in the lemma. The difference of incoming and outgoing direction vectors at $Y$ is a nonzero normal; the coordinate ratio recovers $f'$ as a $C^1$ function on the slice, contradicting maximality of $G$. With two exceptional points one of the gaps has at most one intermediate point for $q\le5$; recover that path first in the same product coordinates, then trace the other at fixed $X$. With one exception take the adjacent preceding point as $X$, the exception as $Y$, and use the neighboring-coordinate argument. This proof does not require least period $q$.
\end{proof}

\section{Scope}
The main rough-arc arguments do not presuppose the formal optics inputs of the $C^2$ result in \href{https://hexagonmath.org/pdf/2612.08505v1}{Wu--Peng}, or any measure-zero assertion for the comparable pieces in \href{https://hexagonmath.org/pdf/2612.13020v1}{Peng--Wu}. The Lipschitz reduction deliberately retains the boundary between the new third-exception argument and the existing one-reflection result. In particular, no general $C^1$ or Lipschitz Ivrii conjecture, or spectral asymptotic, follows.

\par\medskip
\noindent AI tools used: ChatGPT
\end{document}